\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,array}
\usepackage[letterpaper,margin=1.06in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A minimal idempotent approach to the bicentralizer},pdfsubject={Research draft}}
\newtheorem{main}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{remark}\newtheorem*{rem}{Remark}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\uw}{\mathrm{uw}}
\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathcal Z}

\newcommand{\id}{\mathrm{id}}
\newcommand{\vN}{\mathrm W^*}
\newcommand{\Dix}{\mathcal D}

\newcommand{\olco}{\overline{\operatorname{co}}^{\,\uw}}
\newcommand{\tens}{\mathbin{\bar\otimes}}
\title[Minimal idempotent and the bicentralizer]{A minimal idempotent approach to the bicentralizer}
\author[Sinclair]{Thomas Sinclair}
\date{November 19, 2026}
\begin{document}

\begin{abstract}
We revisit Zhou's proofs of the common-MASA and bicentralizer theorems from the perspective of minimal averaging idempotents. In the common-MASA argument, an observation about orthogonal projections supplies the finite unitary averages needed for Zhou's matrix construction. In Zhou's proof of averaging in the continuous core, the analytic step is to show that a positive Schwarz defect vanishes. We give a regular-representation proof of that vanishing. Comparing two modular translates of a generating row gives an $O(\sqrt m)$ bound on the $m$-step error for interval cutoffs.
\end{abstract}

\maketitle

\section{Statement of Results}
All inclusions are unital. An expectation called faithful normal is a faithful normal conditional expectation. The weak relative Dixmier property for $N\subset A$ means that
\[
  \olco\{uxu^*:u\in\U(N)\}\cap(N'\cap A)\ne\varnothing
  \qquad(x\in A).
\]
For a faithful normal state $\phi$ on $N$, write $\mathrm{AC}(N,\phi)$ for the bounded sequences $(a_n)$ in $N$ with $\|a_n\phi-\phi a_n\|_{N_*}\to 0$. The relative bicentralizer $\mathrm B(N\subset A,\phi)$ consists of the $x\in A$ for which $[x,a_n]\to0$ strongly for every such sequence. Write $\mathrm B(N,\phi)$ when $A=N$.

Kadison asked whether an irreducible subfactor contains a maximal abelian subalgebra (MASA) of the ambient factor. Popa solved the type II case with expectation~\cite{P}. Ge and Popa asked whether expectation suffices for factors of arbitrary type~\cite[discussion following Corollary 5.1]{GP}. Marrakchi completed the solution for factors~\cite[Theorem A]{Ma}, \cite[Theorem A(2)]{MaK}. We use the formulation of Zhou~\cite[Theorem G]{Z}, which allows a nontrivial center.

\begin{main}\label{th:masa}
Suppose that $N\subset M$ has separable preduals, admits a faithful normal expectation, and satisfies $N'\cap M=\Z(N)$. There is an abelian von Neumann algebra $D\subset N$ with $D'\cap M=D$.
\end{main}

The core averaging assertion below is Zhou's Theorem~A~\cite{Z}. Houdayer and Marrakchi proved the absolute bicentralizer assertion~\cite[Theorem C]{HM}. As in Zhou~\cite[Corollaries B and C]{Z}, we prove core averaging and apply Haagerup's theorem~\cite[Theorem 3.1]{H} to obtain the absolute assertion. The relative formula requires a further theorem of Marrakchi~\cite[Theorem D, $(3)\Rightarrow(2)$]{Ma}. Given core averaging, his theorem identifies the bicentralizer defined by asymptotically $\phi$-central sequences with the algebra generated by the modular unitaries and the relative commutant. An independent, concurrent proof of the relative assertion for separable preduals appears in~\cite{OA}.

\begin{main}\label{th:core}
Let $N\subset M$ admit a faithful normal expectation $E:M\to N$, and suppose $N$ is countably decomposable. Let $\phi$ be any faithful normal state on $N$ and write $c(M)=c_{\phi\circ E}(M)$. Then $N\subset c(M)$ has the weak relative Dixmier property. In particular, if $N$ is a type $\mathrm{III}_1$ factor with separable predual, then $\mathrm B(N,\phi)=\C1$. More generally,
\[
 \mathrm B(N\subset c(M),\phi)
 =\{\lambda_{\phi\circ E}(t):t\in\R\}''\vee (N'\cap c(M)).
\]
\end{main}

\subsection*{Origins of the arguments}
The common-MASA and core-averaging proofs below are independent of each other.

The author used Ellis' lemma in his 2015 injective-envelope argument~\cite{Ellis,S}. Marrakchi credits it as the inspiration for his use of minimal idempotents in relative Dixmier averaging~\cite{MD}. The left-zero law $pq=p$ on a minimal closed left ideal appears essentially in Berglund--Junghenn--Milnes~\cite[Theorem II.4.3]{BJM}. Matthew Kennedy communicated the lemma and its short proof to the author~\cite[Lemma 4]{S}. Marrakchi proved $eTe=e$ for a minimal idempotent~\cite[Theorem 3.6]{MD}. The author's Remark~5 identifies the two formulations.

For the common MASA, our starting point is Marrakchi's argument for expected inclusions~\cite[Theorem 4.2]{Ma}. The invariant state realizes the idempotents in a minimal left ideal as orthogonal projections, so taking adjoints in $pq=p$ forces them to coincide. This gives the finite-family averaging in Popa's criterion~\cite[Proposition 2.5]{PE}. The matrix construction and Haar computation follow Zhou~\cite[\S6]{Z}, and the successive abelian refinements go back to Popa~\cite{P}. Sections~2--3 give the instances of these arguments needed here. In particular, Lemma~\ref{l:matrix} begins with a finite average of unitary conjugations. The conversion theorem used for the core begins with general inner ucp maps.

Zhou developed his Poisson boundary construction from the work of Izumi and of Das--Peterson~\cite{Iz,DP}. The part of that construction used here is the existence of the row in~\eqref{eq:row}. Zhou's separate dilation theorem uses an idea of Haagerup~\cite[\S2]{HD}. The reduction to a positive Schwarz defect and the use of one-dimensional recurrence to eliminate it are Zhou's~\cite[\S5]{Z}, following the classical cutoff criterion for symmetric Dirichlet forms~\cite[Theorem 1.6.3]{FOT}. Our variation places two modular translates on the diagonal of a $2\times2$ matrix and freezes the row on dyadic intervals. Lemma~\ref{l:twopoint} and Proposition~\ref{p:rec} thereby bound the $m$-step error by $O(\sqrt m)$ and prove recurrence directly. Zhou's core fixed-point theorem~\cite[Proposition 5.6]{Z} enters only in the comparison following our proof of Proposition~\ref{p:fixed}.

\subsection*{Methods and Contributions}

The author proposed revisiting the proofs of Theorems~\ref{th:masa} and~\ref{th:core} using minimal idempotents and directed the inquiry. ChatGPT 6.2 Astra developed the arguments presented here and drafted the manuscript. The author edited the manuscript and made the final editorial decisions.

\section{What a minimal idempotent gives}
Maps are multiplied by composition. Give a space of unital completely positive (ucp) maps the topology of pointwise ultraweak convergence. The closed convex hull of a unital composition semigroup of normal ucp maps is a compact affine right topological semigroup: evaluation on the right is continuous, and normal maps act continuously on the left. Closure under composition follows by taking the two limits successively.

We prove the two minimal-idempotent identities of~\cite[Lemma 4 and Remark 5]{S} for such a semigroup $K$.
\begin{equation}\label{eq:leftzero}
\begin{split}
 &pq=p\quad(p,q\text{ in one minimal closed left ideal}),\\
 &eTe=e\quad(T\in K,\ e\text{ a minimal idempotent}).
\end{split}
\end{equation}
Every nonempty closed left ideal contains a minimal one by compactness and Zorn's lemma. If $J$ is minimal and $q\in J$, then $J=Kq$, so $J$ is compact convex. Let $b_n=n^{-1}\sum_{j=1}^n q^j$. Since $b_nq-b_n=(q^{n+1}-q)/n\to0$ pointwise in norm, every cluster point of $(b_n)$ belongs to $\{p\in J:pq=p\}$. This set is a closed left ideal, hence equals $J$. This proves the first identity and makes every member of $J$ idempotent.

Order idempotents by $f\le e$ when $ef=fe=f$. If $e\in J$ and $f\le e$, then $f=fe\in J$ and $ef=e$, so $f=e$. Conversely, let $e$ be a minimal idempotent and choose a minimal closed left ideal $J$ inside $Ke$. For $q\in J$ we have $qe=q$, and $eq$ is an idempotent with $eq\le e$. Thus $eq=e\in J$, so $J=Ke$. Applying the first identity to $e$ and $Te$ now gives $eTe=e$.
\begin{lem}\label{l:one}
For a normal ucp map $Q$ on $A$, let $K_Q$ be the pointwise ultraweakly closed convex hull of $\{Q^j:j\ge0\}$. Every minimal idempotent $e$ of $K_Q$ satisfies
\[
  Qe=eQ=e,\qquad e(A)=\Fix(Q).
\]
If $\Fix(Q)$ is a von Neumann subalgebra, $e$ is a conditional expectation onto it.
\end{lem}
\begin{proof}
Normality gives $QT=TQ$ for every $T\in K_Q$. Thus $Qe=eQe=e$ by \eqref{eq:leftzero}. Every $T\in K_Q$ fixes each fixed point of $Q$. These two inclusions identify the range. The last assertion follows from Tomiyama's theorem on norm-one projections~\cite{Tom}.
\end{proof}
The second use of \eqref{eq:leftzero} is a version of Marrakchi's proof of weak relative Dixmier averaging for expected inclusions~\cite[Theorem 4.2]{Ma}. Write $\Dix(N,M)$ for the pointwise ultraweakly closed convex hull of the maps $\Ad u$ on $M$, $u\in\U(N)$.
\begin{lem}\label{l:expected}
Let $E:M\to N$ be faithful normal, and suppose $N$ is countably decomposable of type III. There is $p\in\Dix(N,M)$ with $p(M)=N'\cap M$. Consequently, for $\theta_1,\ldots,\theta_s\in M_*$ annihilating $N'\cap M$ and $\varepsilon>0$, there is a finite convex combination $R$ of maps $\Ad u$, $u\in\U(N)$, with $\max_j\|\theta_jR\|<\varepsilon$.
\end{lem}
\begin{proof}
Choose a faithful normal expectation $F:N\to\Z(N)$ (apply Takesaki's theorem to the center and any faithful normal state of $N$). The approximation theorem~\cite[\S3.2]{SZ} gives $F\in\Dix(N,N)$. Compactness lifts $F$ to the restriction of an element of $\Dix(N,M)$. The elements $T$ with $T|_N=F$ form a nonempty closed left ideal, since every averaging map fixes the center of $N$. Choose a minimal closed left ideal $J$ inside it.

For $T\in J$, bimodularity and normality of $E$ give $ET=FE$. Thus $T$ preserves the faithful normal state $\rho=\omega FE$, where $\omega$ is any faithful normal state of $\Z(N)$. Schwarz's inequality implements $T$ by a contraction on $L^2(M,\rho)$. Every $T\in J$ is idempotent by \eqref{eq:leftzero}, so its implementation is an orthogonal projection. For $p,q\in J$, taking Hilbert space adjoints in $pq=p$ and using $qp=q$ gives equality of their implementations. Faithfulness gives $p=q$. The singleton $J=\{p\}$ is a left ideal, so $\Ad u\,p=p$ for all $u\in\U(N)$. Every inner average fixes $N'\cap M$ pointwise. This identifies $p(M)$.

For the predual assertion, take finite averages $R_\alpha$ converging to $p$. Then $(\theta_jR_\alpha)_j$ converges weakly to zero in $(M_*)^s$, by evaluation on $M^s$. Convexity gives zero in the norm closure of the same set of tuples.
\end{proof}
\section{From unitary averages to a common MASA}
Write $N_\perp=\{\theta\in M_*:\theta|_N=0\}$. For a full matrix algebra $F$, let $\Psi_F$ be Haar averaging over $\U(F)$. For a finite-dimensional abelian algebra $D$ with atoms $e$, set $\Phi_D(x)=\sum_e exe$. Both maps project onto the corresponding relative commutants.

\begin{lem}\label{l:matrix}
Suppose $N$ is properly infinite, and $R=\sum_{i=1}^d t_i\Ad u_i$ with $u_i\in\U(N)$ and $\sum t_i=1$, $t_i\ge0$. There are unital matrix algebras $F_n\subset N$ and isomorphisms $\alpha_n:M\to F_n'\cap M$ with $\|\theta\alpha_n-\theta R\|\to0$ for every $\theta\in M_*$.
\end{lem}
\begin{proof}
For $d=1$, take $F_n=\C1$ and $\alpha_n=\Ad u_1$. Suppose $d\ge2$. We specialize the matrix dilation in~\cite[Proposition 6.3]{Z} to a convex combination of unitary conjugations. In a unital copy of $B(\ell^2)$ inside $N$ choose isometries $s_{1,n},\ldots,s_{d,n}$ with orthogonal ranges summing to $1$, with $s_{1,n}^*\to1$ strongly and $s_{j,n}^*\to0$ strongly for $j>1$. To do this, let $s_{1,n}$ fix the first $n$ basis vectors, partition the remaining basis into $d$ infinite sets, and use the first set for the rest of its range. Use the other sets for the remaining ranges. Choose a scalar unitary matrix $V$ with first row $(\sqrt{t_i})_i$, and put
\[
 w_{i,n}=\Big(\sum_{j=1}^d V_{ji}s_{j,n}\Big)u_i,\qquad
 \alpha_n(x)=\sum_i w_{i,n}xw_{i,n}^*.
\]
These isometries have orthogonal ranges summing to $1$. The products $w_{i,n}w_{j,n}^*$ form matrix units for $F_n$. Direct multiplication shows $\alpha_n(M)=F_n'\cap M$, with inverse $b\mapsto w_{1,n}^*bw_{1,n}$. Finally $w_{i,n}^*\to\sqrt{t_i}u_i^*$ strongly. Testing on vector functionals gives norm convergence in the predual, since $\omega_{\xi,\eta}\circ(w\,\cdot\, w^*)=\omega_{w^*\xi,w^*\eta}$.
\end{proof}

\begin{lem}\label{l:local}
Assume $N'\cap M=\Z(N)$, with a faithful normal $E:M\to N$ and separable preduals. If $N$ is finite or of type III, then for every finite family $\theta_j\in N_\perp$ and $\varepsilon>0$ there exists a finite-dimensional abelian $D\subset N$ with $\|\theta_j|_{D'\cap M}\|<\varepsilon$ for all $j$.
\end{lem}
\begin{proof}
\emph{Type III.} Choose $R$ by Lemma~\ref{l:expected} with $\max_j\|\theta_jR\|<\varepsilon/6$. By Lemma~\ref{l:matrix}, for some $n$ we have $\max_j\|\theta_j\alpha_n-\theta_jR\|<\varepsilon/6$. Put $F=F_n\simeq M_r(\C)$. Since $\Psi_F$ is a norm-one projection onto $F'\cap M$ and $\alpha_n$ is an isometric isomorphism onto it, both maps take the unit ball of $M$ onto the unit ball of $F'\cap M$. Thus $\|\theta_j\Psi_F\|=\|\theta_j\alpha_n\|<\varepsilon/3$ for every $j$. We give the matrix pinching argument of~\cite[Lemma 6.4 and Proposition 6.5]{Z}. Write $N=F\tens N_0$. By Haagerup--St{\o}rmer~\cite[Theorem 11.1]{HS}, choose a faithful normal state $\chi$ on the continuous algebra $N_0$ whose centralizer contains unital matrix algebras of arbitrarily large size. Then $\rho=(\tr_r\otimes\chi)E$ centralizes $F$ and these additional matrices. With $\|x\|_2^2=\rho(x^*x)$, choose $a_j\in M$ so that $\theta_j$ differs from $\rho(a_j^*\,\cdot\,)$ by less than $\varepsilon/9$. Such functionals are norm dense by faithfulness and Hahn--Banach.

Put $b_j=a_j-\Psi_F(a_j)$. Enlarge $F$ inside $N_\rho:=N\cap M_\rho$ to $G=F\vee M_k(\C)\simeq M_{d}(\C)$, $d=rk$. Then $\Psi_G(b_j)=0$. For a randomly conjugated diagonal $D\subset G$,
\[
  \int \|\Phi_D(b_j)\|_2^2\,dD=\frac{1}{d+1}\|b_j\|_2^2.
\]
Indeed, on $L^2(M_d,\tr_d)$ the Haar mean of diagonal projections commutes with the conjugation action. On traceless matrices that action is irreducible, and the mean has scalar $(d-1)/(d^2-1)$ by its trace. On scalars it is the identity. Tensor with the identity on $G'\cap M$ and use that each $\Phi_D$ is an orthogonal projection for $\rho$. Choose $k$ large and a $D$ with $\sum_j\|\Phi_D(b_j)\|_2^2<(\varepsilon/3)^2$. Decomposing $\theta_j\Phi_D$ through $\Psi_F+(\id-\Psi_F)$ and using $\rho$-preservation gives
\[
  \|\theta_j\Phi_D\|
  \le \|\theta_j\Psi_F\|+\|\Phi_D(b_j)\|_2+
             2\|\theta_j-\rho(a_j^*\,\cdot\,)\|<\varepsilon .
\]

\emph{Finite $N$.} We use the minimization in~\cite[Proposition 6.6]{Z}, averaging its residual tuple directly in $L^2$. Set $\rho=\tau E$ for a faithful normal tracial state $\tau$ on $N$. Then $N\subset M_\rho$. Approximate $\theta_j$ in norm by $\rho(b_j^*\,\cdot\,)$ with $E(b_j)=0$: first approximate without this condition, then compose with $\id-E$, using $\theta_j E=0$. It suffices to show
\begin{equation}\label{eq:inf}
 t=\inf_D\sum_j\|\Phi_D(b_j)\|_2^2=0,
\end{equation}
where $D$ ranges over the unital finite-dimensional abelian von Neumann subalgebras of $N$. We recall the corner commutant identity used in~\cite[Lemma 6.1]{Z}. For a projection $e\in N$ with central support $z$ in $N$, choose partial isometries $v_i\in N$, including $v_0=e$, whose initial projections lie under $e$ and whose orthogonal final projections sum to $z$. Such a family exists by projection comparison. If $x\in(eNe)'\cap eMe$, then $\widetilde x=\sum_i v_ixv_i^*$ is bounded and supported on $z$. It commutes with $N$ because $x$ commutes with each matrix entry $v_i^*av_j\in eNe$ for $a\in N$. Since $e\widetilde x e=x$, compression gives $(eNe)'\cap eMe=e(N'\cap M)$.

Choose $D$ within $\delta>0$ of the infimum in~\eqref{eq:inf} and write $c_j=\Phi_D(b_j)$, $L=D'\cap N$. The corner identity gives $L'\cap M=\bigoplus_{e\text{ atom of }D}e\Z(N)\subset N$. Also $E(c_j)=0$.

The norm-closed convex hull of the diagonal $\U(L)$-orbit of $(c_j)_j$ in $\bigoplus_j L^2(M,\rho)$ contains zero. Indeed, its least-norm vector is invariant. Convex averages stay uniformly operator bounded in each coordinate, so an ultraweak cluster point of a minimizing sequence represents this vector. Each coordinate belongs to $L'\cap M\subset N$ and has expectation zero. Thus one can choose $u\in\U(L)$ with $\operatorname{Re}\sum_j\langle uc_ju^*,c_j\rangle_2<\delta$. By the spectral theorem and a small perturbation we may take $u$ of finite spectrum. For $D_1=D\vee\vN(u)$, the pinching $\Phi_{D_1}$ has the same value on $c_j$, $uc_ju^*$ and $b_j$. Orthogonal contractivity gives
\[
 t\le \tfrac14\sum_j\|c_j+uc_ju^*\|_2^2
 < \tfrac12(t+\delta)+\tfrac12\delta.
\]
Let $\delta\downarrow0$. Equation~\eqref{eq:inf} and Cauchy--Schwarz give the predual assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:masa}]
Split the semifinite part of $N$ into countably many orthogonal finite projections summing to its unit and keep the type III part as one corner. This is possible by countable decomposability. The corner commutant identity and compression of $E$ preserve the hypotheses. Common MASAs in these corners have a common-MASA direct sum: their units force any commuting element to be block diagonal. We can therefore suppose $N$ is finite or type III. Every nonzero corner of $N$ has the same respective property.

Given a finite-dimensional abelian $D_0\subset N$, apply Lemma~\ref{l:local} in the corners of its $h$ atoms to the restrictions of $\theta_1,\dots,\theta_s\in N_\perp$, with tolerance $\varepsilon/h$. Their direct sum is a refinement $D_1\supset D_0$ with $\|\theta_j|_{D_1'\cap M}\|<\varepsilon$. Take a norm-dense sequence $(\theta_j)$ in $N_\perp$. Inductively refine for the first $n$ functionals with tolerance $2^{-n}$. For $D_\infty=\bigvee_n D_n$, every $\theta_j$ vanishes on $D_\infty'\cap M$. Hence $D_\infty'\cap M\subset N$. A MASA $D$ of $N$ containing $D_\infty$ satisfies $D'\cap M=D$.
\end{proof}

\section{Two modular translates of a symmetric channel}
For the moment $N$ has separable predual. Given $E:M\to N$ and a faithful normal state $\phi$ on $N$, put $\rho=\phi E$. In the standard representation write $\xi=\xi_\rho$. By~\cite[Example 3.9]{Z}, there is a countable row $(y_i)$ in $N$ generating $N$ as a von Neumann algebra, such that
\begin{equation}\label{eq:row}
 \sum_i y_i y_i^*=1,\qquad \sum_i\|y_i\|^2<\infty,\qquad
 \sigma_{i/2}^{\phi}(y_j^*)=y_{\bar j}.
\end{equation}
Here $j\mapsto\bar j$ permutes the indices and the modular continuation is bounded. The associated map $Q(x)=\sum_i y_i x y_i^*$ preserves $\phi$ on $N$, hence preserves $\rho$ on $M$ by bimodularity of $E$. For a tracial $\phi$ the row has an elementary construction. Take a generating sequence of unitaries $(u_j)_{j\ge1}$ and include $2^{-(j+1)/2}u_j$ and $2^{-(j+1)/2}u_j^*$ for each $j$. The squared coefficients sum to one, adjunction exchanges each pair, and each of the corresponding unitary conjugations preserves $\phi$. The modular group of $\rho$ restricts to that of $\phi$ on $N$.

In the regular representation on $L^2(\R;L^2(M,\rho))$, the copy of $y_i$ in $c_\rho(M)$ acts by multiplication by $Y_i(s)=\sigma_{-s}^\rho(y_i)$. For a word $w=i_1\cdots i_m$ write $Y_w(s)=Y_{i_1}(s)\cdots Y_{i_m}(s)$. Our estimate compares an $m$-step row at two real parameters.
\begin{lem}\label{l:twopoint}
There is $L<\infty$ such that, for all $s,t\in\R$ and $m\ge1$,
\[
 D_m(s,t):=\sum_{|w|=m}\|(Y_w(s)^*-Y_w(t)^*)\xi\|^2
 \ \le\ mD_1(s,t)\ \le\ m L^2 |s-t|^2.
\]
\end{lem}
\begin{proof}
Let $\Delta=\Delta_\rho$ and $v_i=y_i^*\xi$. Tomita's identity gives $\|\Delta^{1/2}v_i\|=\|y_i\xi\|$, and \eqref{eq:row} gives $\Delta^{-1/2}v_i=y_{\bar i}\xi$. Since $(\log x)^2\le x+x^{-1}-2$ for $x>0$, the spectral theorem gives $L^2:=\sum_i\|(\log\Delta)v_i\|^2<\infty$. Now $Y_i(s)^*\xi=\Delta^{-is}v_i$. The scalar bound $|e^{-isa}-e^{-ita}|\le|s-t|\,|a|$ proves the one-step estimate.

For the iteration, set $\eta=\tr_2\otimes\rho$ on $B=M_2(M)$ and
\[
 z_i=\diag(Y_i(s),Y_i(t)),\qquad T(x)=\sum_i z_i xz_i^*.
\]
The two diagonal entries use the same permutation in \eqref{eq:row}, so $\sigma_{i/2}^\eta(z_j^*)=z_{\bar j}$. We record why this gives a self-adjoint contraction. In Haagerup $L^2(B)$ write $h=h_\eta$ and $j(x)=h^{1/4}x h^{1/4}$. On the dense range $j(B)$ put $Sj(x)=j(Tx)$. For $a\in\operatorname{Dom}(\sigma_{i/2}^\eta)$, analytic continuation of the modular implementation $\sigma_t^\eta(a)=h^{it}ah^{-it}$ gives $a h^{1/2}=h^{1/2}\sigma_{i/2}^\eta(a)$ in $L^2(B)$~\cite[Lemma~12.5 and its proof]{Hiai}. Taking $a=z_i^*$ gives $z_i^*h^{1/2}=h^{1/2}z_{\bar i}$. Hence cyclicity of the $L^1$ pairing gives, with inner product linear in the first variable,
\begin{align*}
 \langle j(Tx),j(y)\rangle
 &=\sum_i\Tr\!\left(z_i^*h^{1/2}y^*h^{1/2}z_i x\right)\\
 &=\sum_i\Tr\!\left(h^{1/2}z_{\bar i}y^*z_{\bar i}^*h^{1/2}x\right)
 =\langle j(x),j(Ty)\rangle .
\end{align*}
Here $\Tr$ denotes the canonical functional on Haagerup $L^1$. All sums converge by norm-square summability. Also $\|S^n j(x)\|_2\le\|T^nx\|\le\|x\|$. Iterating $\|Sv\|^2\le\|S^2v\|\|v\|$ on $j(B)$ gives $\|Sv\|\le\|v\|$. Thus $S$ extends to a self-adjoint contraction.

Let $v=\sqrt2\,j(e_{12}\otimes1)$, a unit vector. The $(1,2)$ entry of $T^m(e_{12}\otimes1)$ is $\sum_wY_w(s)Y_w(t)^*$. Each diagonal row has $\sum_wY_w(r)Y_w(r)^*=1$. Expanding the squares and taking real parts now gives
\[
 D_m(s,t)=2\langle(1-S^m)v,v\rangle.
\]
The scalar inequality $1-a^m\le m(1-a)$ on $[-1,1]$ finishes the proof.
\end{proof}

\section{Interval recurrence and the continuous core}
The interval projections used below live in the ambient regular representation. This lets us cut off the modular parameter without any domain assumptions on the element being averaged.

\begin{prop}\label{p:rec}
Let $I$ be a bounded interval of positive length. Put $B_I=M\tens B(L^2I)$, let $Y_i$ denote multiplication by $Y_i(s)$ on $I$, and set $Q_I(b)=\sum_iY_i bY_i^*$. Every bounded self-adjoint $b\in B_I$ with $Q_I(b)\ge b$ satisfies $Q_I(b)=b$.
\end{prop}
\begin{proof}
For the partition of $I$ into $k=2^r$ equal intervals $J$, put $f_J=|J|^{-1/2}1_J$ and
\[
 \omega_k=\sum_J\omega_{\xi\otimes f_J},\qquad \Psi=\rho\otimes\Tr_{L^2I}.
\]
The step spaces increase to $L^2I$, so $\omega_k\uparrow\Psi$ on positive elements.

First, $\Psi Q_I=\Psi$ on the positive cone. Here is a direct verification. For $I=(a,a+\ell)$ let $U(s)=e^{2\pi i(s-a)/\ell}$ act by multiplication, $f_0=\ell^{-1/2}1_I$, and set
\[
  H(b)=\sum_{n\in\mathbb Z}(1\otimes U)^n b(1\otimes U)^{-n},
  \qquad b\ge0,
\]
in Haagerup's extended positive cone~\cite[\S1]{HW}. The Fourier basis gives $\Psi(b)=\omega_{\xi\otimes f_0}(H(b))$. Invariance under $1\otimes U$ puts $H(b)$ in the extended positive cone of $M\tens L^\infty(I)$: its bounded spectral truncations commute with $1\otimes U$, which generates the multiplication algebra on $L^2I$. On this diagonal algebra $Q_I$ acts fiberwise and preserves $\omega_{\xi\otimes f_0}$, since each translated row preserves $\rho$. Normality gives the identity for extended positive elements as well. Since $Q_I$ commutes with $\Ad(1\otimes U)$, we have $H(Q_Ib)=Q_I H(b)$, proving invariance.

We next bound the error at finite $k$. For $t_J$ the midpoint of $J$, compare the two vector families
\[
  g_{J,w}(s)=f_J(s)Y_w(s)^*\xi,\qquad
  h_{J,w}(s)=f_J(s)Y_w(t_J)^*\xi,\qquad |w|=m.
\]
Their vector functionals sum to $\omega_k Q_I^m$ and $\omega_k$, respectively. The second assertion follows on elementary tensors from stationarity of the row at $t_J$, and on $B_I$ by normality. Each family has total squared norm $k$. Lemma~\ref{l:twopoint} gives
\[
 \sum_{J,w}\|g_{J,w}-h_{J,w}\|^2
 \le m L^2\sum_J |J|^{-1}\int_J |s-t_J|^2\,ds
 =\frac{m L^2 |I|^2}{12k}.
\]
By $\|\omega_g-\omega_h\|\le(\|g\|+\|h\|)\|g-h\|$ and Cauchy--Schwarz,
\begin{equation}\label{eq:sublinear}
 \|\omega_k Q_I^m-\omega_k\|\le \frac{L |I|}{\sqrt3}\sqrt m .
\end{equation}
The functionals here have mass $k$. The independence of the right side from $k$ is what permits passage to the faithful weight.

Put $d=Q_I b-b\ge0$. Telescoping gives
\[
 \omega_k\left(\sum_{j=0}^{m-1}Q_I^j d\right)
 =(\omega_k Q_I^m-\omega_k)(b)
 \le \frac{L |I|}{\sqrt3}\sqrt m\,\|b\| .
\]
For fixed $m$ take $k\to\infty$ along powers of two. Positivity and invariance identify the left side in the limit as $m\Psi(d)$. Divide by $m$ and let $m\to\infty$. Faithfulness gives $d=0$.
\end{proof}

\begin{prop}\label{p:fixed}
In the regular representation let $A$ be any intermediate von Neumann algebra
\[
 \pi_\rho(N)\subset A\subset M\tens B(L^2\R).
\]
For the inner ucp map $Q_A$ on $A$ with row $(\pi_\rho(y_i))$, we have $\Fix(Q_A)=\pi_\rho(N)'\cap A$. In particular this holds for $A=c_\rho(M)$.
\end{prop}
\begin{proof}
If $Q_A(a)=a$, let $P_I=1\otimes1_I$ and $a_I=P_IaP_I\in B_I$. The projection $P_I$ commutes with each multiplication operator $\pi_\rho(y_i)$. Thus $Q_I(a_I)=a_I$. Schwarz's inequality makes $a_Ia_I^*$ subharmonic, so Proposition~\ref{p:rec} gives
\[
 0=Q_I(a_Ia_I^*)-a_Ia_I^*
   =\sum_i(Y_i a_I-a_IY_i)(Y_i a_I-a_IY_i)^* .
\]
Each term vanishes. Applying the argument to $a^*$ gives commutation with the adjoints as well. As $I$ increases to $\R$, $P_I\to1$ strongly, so $a$ commutes with all $\pi_\rho(y_i)$ and their adjoints. These generate $\pi_\rho(N)$. Conversely, the row identity fixes every element commuting with $\pi_\rho(N)$.
\end{proof}

\begin{rem}
The scope of Proposition~\ref{p:fixed} also follows from Zhou's core fixed-point theorem~\cite[Proposition 5.6]{Z} by amplification. To see this, put $C=c_\rho(M)$ and $K=L^2(\R)$. For the row $(y_i\otimes1)$ in $C\tens B(K)$, an operator is fixed precisely when each matrix entry is fixed in $C$. Zhou's theorem identifies these entries with $N'\cap C$. The decomposable unitary $W\in C\tens L^\infty(\R)$ given by $W(s)=\lambda_\rho(-s)$ carries $y_i\otimes1$ to the multiplication operator $s\mapsto\sigma^\rho_{-s}(y_i)$ by conjugation. Thus the fixed operators for the translated row are exactly those commuting with $\pi_\rho(N)$. Intersecting with $A$ gives the assertion. The interval argument above proves the requisite fixed-point identity directly.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{th:core}]
The state $\rho=\phi\circ E$ is faithful and normal on $M$, so $M$ is also countably decomposable. First suppose $N$ has separable predual and set $A=c_\rho(M)$. By Lemma~\ref{l:one} and Proposition~\ref{p:fixed}, a minimal idempotent in $K_{Q_A}$ is an expectation of $A$ onto $N'\cap A$. Each power of $Q_A$ is $N$-inner, meaning it has a row of coefficients in $N$, and so is every finite convex combination of these powers. Consequently, for every $x\in A$ the ultraweak closure of its $N$-inner ucp images meets $N'\cap A$. For properly infinite $N$, Zhou's matrix dilation theorem~\cite[Theorem 4.1]{Z} converts precisely this condition into the weak relative Dixmier property. For finite $N$, choose $\phi$ tracial. Then $Q_A$ itself is a countable convex average of unitary conjugations, a norm limit of finite averages. Its powers and their convex combinations lie in $\Dix(N,A)$.

For mixed $N$ choose $\phi$ tracial on its finite summand. If $p,q$ are the units of the finite and properly infinite summands, then $p,q\in M_\rho$, and the corners of $c_\rho(M)$ are the cores of the corresponding corners of $M$ with their normalized restricted states. The average of $\id$ and $\Ad(p-q)$ sends $x$ to $pxp+qxq$. Average the two corners independently, using products of the two finite probability distributions on the block-diagonal unitaries. The resulting limit commutes with $N$. The canonical change-of-state isomorphism of cores fixes $M$, so the conclusion holds for every original choice of $\phi$.

For countably decomposable $N$, fix $\phi$ and take the increasing net of von Neumann algebras $N_i$ generated by the rational modular translates of finite subsets of $N$. Each has separable predual and is $\sigma^\phi$-invariant by continuity, hence has a $\phi$-preserving faithful normal expectation $E_i:N\to N_i$. (A countably generated algebra with a faithful normal state has separable predual by the GNS construction.) Use $E_i E$ for $N_i\subset M$. The resulting state on $M$ is still $\rho$. For each $x\in c_\rho(M)$ choose an $N_i$-average limit $x_i$ commuting with $N_i$. An ultraweak cluster point along the directed net commutes with $\bigvee_iN_i=N$ and stays in the closed convex $N$-unitary orbit of $x$.

Haagerup's criterion~\cite[Theorem 3.1]{H} applied to $M=N$ gives the absolute assertion. For the relative identity we invoke~\cite[Theorem D, $(3)\Rightarrow(2)$]{Ma}. Marrakchi proves this implication in~\cite[Theorem 8.11]{Ma}, using the ultrapower implementation of binormal states through~\cite[Theorems 2.9 and 7.17]{Ma}.
\end{proof}
\begin{rem}
The two identifications of an idempotent's range use different information. In Lemma~\ref{l:expected} an invariant faithful state turns the entire minimal left ideal into orthogonal projections. In the core the invariant object used on each interval is a semifinite weight. A positive Schwarz defect could have infinite weight a priori. The finite functionals in \eqref{eq:sublinear} first bound that weight and then force it to vanish. This is the point at which the modular symmetry enters the idempotent proof.
\end{rem}

\appendix

\section{The results and their sources}
Theorem~\ref{th:masa} constructs a common MASA. Theorem~\ref{th:core} first establishes averaging in the continuous core, then deduces the bicentralizer conclusions. The specialized inputs for each stage are listed below.

\smallskip
{\small\setlength{\extrarowheight}{2pt}\renewcommand{\arraystretch}{1.10}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.17\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.37\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.41\linewidth}@{}}
\hline
\textbf{Conclusion} & \textbf{Quoted input} & \textbf{Argument given here}\\
\hline
Common MASA, semifinite $N$ &
Basic projection and trace theory. &
Finite-corner reduction, $L^2$ minimization, successive abelian refinements, and maximality in $M$.\\[3pt]
Common MASA, type III $N$ &
Str\u{a}til\u{a}--Zsid\'o~\cite[\S3.2]{SZ} approximate an expectation onto $\Z(N)$ by inner averages. Haagerup--St{\o}rmer~\cite[Theorem 11.1]{HS} supply a state with large matrix algebras in its centralizer. &
An averaging projection onto $N'\cap M$, simultaneous predual averaging, the matrix construction for finite unitary averages, and Haar pinching to an abelian algebra.\\[3pt]
Weak relative Dixmier property in $c(M)$ &
Zhou's symmetric generating row for a general state~\cite[Example 3.9]{Z}. For properly infinite $N$, Zhou's conversion of inner ucp averaging to unitary averaging~\cite[Theorem 4.1]{Z}. &
Two-point estimate, invariant interval weight, cutoff estimate, and vanishing of the Schwarz defect. These yield the averaging projection. The tracial row and the reductions are also given here.\\[3pt]
Absolute and relative bicentralizers &
Haagerup's absolute core criterion~\cite[Theorem 3.1]{H} and Marrakchi's relative core criterion~\cite[Theorem D]{Ma}. &
We apply each criterion to the core averaging just proved. The identification with the corresponding bicentralizer is the content of the cited criterion.\\
\hline
\end{tabular}\par}

\smallskip\noindent We assume the usual projection and type theory of von Neumann algebras, Tomita--Takesaki theory (including state-preserving conditional expectations), the regular representation of the continuous core, its behavior under corners and change of state, and the symmetric embedding and trace pairing in Haagerup $L^2$. Section~2 derives the required minimal-idempotent identities from compactness and convexity.

\end{document}